\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,xcolor,booktabs}
\definecolor{ink}{RGB}{13,82,92}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Negative eigenvalue growth and three-point tests for Hecke zeros},pdfauthor={Zhongpai Gao}}
\newtheorem{main}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\LL}{L_\xi}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{\vspace{-2em}Negative eigenvalue growth and\\ three-point tests for Hecke zeros}
\author{Zhongpai Gao}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For an infinite-order Hecke character of $\Q(\sqrt2)$ we recover the
supremum of the real parts of its zeros from the positive part of
$u_j^2-u_{j-1}u_{j+1}$, where the $u_j$ sample a smoothed explicit
formula. The largest such value in every late block gives the same
exponential rate, even if the supremum is never attained. The test
uses no zero list. We also extend an ordered eigenvalue growth law
of Diaconu to two smoothed integral operators for this character.
Under stated density and zero-free
region inputs we reduce this test to pairs of split primes at intermediate
logarithmic separation. The discarded ranges cost
$O_\eps(X^{0.659+\eps})$ for $X=e^T$. The signed sum in the remaining
range is open.
\end{abstract}

\section{What can three samples detect?}\label{intro}
A zero at $\tfrac12+b+i\gamma$ produces a term proportional to
$e^{bt+i\gamma t}$ in a suitably smoothed explicit formula. Even a single
conjugate pair can be hard to see at a prescribed time. For example,
$u(t)=e^{bt}\cos(\gamma t+\alpha)$ vanishes for some choices of the
phase $\alpha$. Yet
\begin{equation}\label{toy}
 u(t)^2-u(t-h)u(t+h)=e^{2bt}\sin^2(\gamma h).
\end{equation}
The phase has disappeared. There are two difficulties with using this
calculation for an $L$-function. Several different frequencies create
cross terms of either sign. Also, a frequency with $\gamma h\in\pi\Z$
is invisible to this test.

The direction of the test matters. A positive sum of real
exponentials has $u(t)^2\le u(t-h)u(t+h)$ by Cauchy--Schwarz.
Two terms $a e^{bt}$ and $c e^{dt}$ contribute
$-2ac\,e^{(b+d)t}(\cosh((b-d)h)-1)$ to the difference. The positive
part alone would miss such growth when both coefficients are positive.

We treat both difficulties for one infinite-order Hecke character. Write
$K=\Q(\sqrt2)$, let a prime on an element denote conjugation, and put
\[
 \ell_0=\log(1+\sqrt2),\qquad \tau=\pi/\ell_0,\qquad
 \xi((\alpha))=|\alpha/\alpha'|^{i\tau},\qquad
 \LL(s)=L_K(s,\xi).
\]
The norm and the angle of a prime ideal enter together. If
$(p)=\pp\pp'$ splits and $\xi(\pp)=e^{i\theta_p}$,
the two ideals contribute $2\cos\theta_p$ at $p$.
We write $\rho=\tfrac12+\lambda$ for a nontrivial zero,
$m_\lambda$ for its order, and
\[
 \beta_\xi=\sup_\rho\re\rho,\qquad b_*=\beta_\xi-\tfrac12 .
\]
Every supremum in this paper ranges over all heights unless a height
restriction is displayed.

\subsection{Two measurements of the same boundary}
Our normalization of the smoothed explicit formula uses
\begin{align}
 W(s)&=\frac{1-(3/2)^{-s}}{s}(1-2^{-s})(1-2^{1-s}),\notag\\
 A(z)&=W(\tfrac12+z)W(\tfrac12-z),&
 D(z)&=A(z)\exp(1-\cos z), \label{weights}\\
 U_P(t)&=\sum_{\lambda}m_\lambda P(\lambda)e^{\lambda t}
       \qquad(P=A,D),& U&=U_D.\notag
\end{align}
We sum over distinct offsets. Both kernels are real and even.
Section~\ref{explicit} computes them from prime powers and the two real
places. The additional smoothing in $D$ lets us sample a short block
without confusing high frequencies with low ones.

On complex $L^2[0,T]$ form the self-adjoint integral operator with kernel
$U_P(t-s)$. Arrange the absolute values of its negative eigenvalues in
decreasing order, repeated with multiplicity and padded by zeros. Write
$\nu_j(P,T)$ for entry $j$. Define
\[
 \alpha_j=\sup\bigl(\{0\}\cup
 \{b>0:\#\{\lambda:\re\lambda\ge b\}\ge j\}\bigr).
\]
Thus two different ordinates count separately, while a double zero
at one point contributes only one entry.

\begin{main}[Ordered growth]\label{ordered}
For $P=A$ or $D$ and every fixed $j\ge1$,
\[
       \lim_{T\to\infty}T^{-1}\log(1+\nu_j(P,T))=\alpha_j .
\]
For the character above, $\alpha_1=\alpha_2=b_*$.
\end{main}

In particular, an upper bound $e^{dT+o(T)}$ for the second negative
magnitude along any unbounded sequence would imply
$\beta_\xi\le\tfrac12+d$, for $d\ge0$. The operator allows arbitrary
test functions. Our second result replaces this freedom by a search
over adjacent triples. Set
\begin{align}
 H&=\log(16(T+2)),\quad h=H^{-1},\quad N=\lceil H(\log(2H))^3\rceil ,
 \label{grid}\\
 u_j&=U(T+jh),\quad \Delta_j=u_j^2-u_{j-1}u_{j+1},\quad
 M_N(T)=\max_{|j|\le N}(\Delta_j)_+ .\notag
\end{align}
Here $x_+=\max(x,0)$. One block uses $2N+3$ samples, including its
two end neighbours.

\begin{main}[Three consecutive samples]\label{three}
With \eqref{grid},
\[
    \lim_{T\to\infty} T^{-1}\log(1+M_N(T))=2b_* .
\]
Consequently, for $d\ge0$, the inequality $\beta_\xi\le\tfrac12+d$
is equivalent to $M_N(T)\le e^{(2d+o(1))T}$ along some unbounded
sequence of starting times. Under the density bound at $0.83$ in
\eqref{density}, the same equivalence holds for $d\ge0.33$ with
$N=\lceil H\log H\rceil$.
\end{main}

This is a one-sided test. A large negative value of $\Delta_j$ costs
nothing. The location of the successful triple may change from block to
block. In Section~\ref{sampling} we first find a large sample by
interpolation. If every positive determinant were small, the even
neighbours on one side of this sample would retain its sign and size.
We then average those neighbours with positive weights that cancel
all the relevant oscillations. This is where the absence of a real
zero matters.

\subsection{The arithmetic question left by the test}
Theorem~\ref{pairs} gives a conditional simplification of the prime
side. With $X=e^T$, the prime pairs that remain have
\[
        X^{-9/100}<|\log(p/q)|<(\log X)/25.
\]
At the target $\beta_\xi\le5/6$, the allowed exponent for their
signed sum is $2/3$. The two removed ranges cost less than this,
under the inputs in Section~\ref{ranges}. The middle range retains
both $\cos(\theta_p-\theta_q)$ and $\cos(\theta_p+\theta_q)$.
The reduction gives no numerical improvement of the zero-free region.

\subsection{Relation to earlier results}
Bombieri's finite inertia calculation \cite[\S7, Theorem 8]{Bombieri}
explains why a reflected pair gives one negative direction.
Le Blanc \cite[Corollary 15.2]{V} treats the limiting negative index
on expanding intervals and \cite[Theorem 16.1 and Corollary 16.2]{V}
studies growth of smoothed translations. Suzuki \cite{Suzuki} develops
an operator framework for the Weil form. Connes and Kastoris
\cite[Theorem 1.1]{CK} give an upper bound for the lowest eigenvalue
in their zeta setting.

The closest precedent for Theorem~\ref{ordered} is Diaconu
\cite[Theorem 3.26]{Diaconu}. His normalized finite matrices for
zeta and quadratic Dirichlet characters already give the individual
rates, counting distinct zeros and allowing an unattained supremum.
His Theorems 3.30--3.31 also study mixed pairings on short intervals.
We adapt the growth law to compact integral operators for an
infinite-order character, using truncated Gaussians and interpolation.
Smoothing changes the test norm. Our main question is how much of
this information survives if only three consecutive values are available
at each location. The proof of Theorem~\ref{three} is independent of
the operator estimate.

The three intervals in \eqref{weights} come from Mendelson
\cite[\S9.1]{Mendelson}. We use the test function only. The character
here has infinite image. Our earlier work \cite{AT} uses angular
windows and a signed sum over scales. An unpublished Gaussian
calculation \cite{Gauss} suggested testing four translates.
Here the four translates arise from a single adjacent determinant,
and the proof handles all sufficiently late blocks.
Theorems~\ref{ordered} and~\ref{three} with the longer grid use
classical analytic inputs only. The density estimate of \cite{GaoL}
and the half-plane in \cite{Liu} enter separately below.

\section{The character and its real axis}\label{theta}
We give the real-axis argument in detail because a single real
exponential has zero determinant in \eqref{toy}. The proof also
supplies the normalization for the explicit formula.

The ring $\OO=\Z[\sqrt2]$ is norm Euclidean. Rounding both coefficients
of an element of $K$ leaves an error of absolute norm at most $1/2$.
Its units are generated by $-1$ and $1+\sqrt2$ (the latter is the
smallest unit greater than one in the first embedding, as follows
from $|a^2-2b^2|=1$). Hence $\xi$ is well defined, with trivial finite
conductor. At any split prime it has infinite order. Indeed, if a power
of the phase were one, a power of the absolute ratio of the two
generators would be a power of $(1+\sqrt2)^2$. This contradicts the
opposite valuations of the ratio at the two primes. The character is
trivial on rational generators and is not a norm twist.

Let $d_K=\sqrt8$, $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and define
\begin{equation}\label{completion}
 \gamma(s)=\Gamma_\R(s+i\tau)\Gamma_\R(s-i\tau),\qquad
 Z(z)=d_K^s\gamma(s)\LL(s),\qquad s=\tfrac12+z.
\end{equation}
For an integral ideal $I=(\alpha)\ne0$ put
$l_I=\log NI$ and $u_I=\tfrac12\log|\alpha/\alpha'|\pmod{\ell_0}$.
Using the two real embeddings $b_1,b_2$, set
\[
 H_I(t,x)=\sum_{0\ne b\in I}
 \exp\{-\pi e^t d_K^{-1}(e^{-2x}b_1^2+e^{2x}b_2^2)\},\qquad
 k_I(t)=2e^{t/2}\int_0^{\ell_0}H_I(t,x)e^{2i\tau x}\,dx .
\]
Multiplication by $\alpha$ shifts $(t,x)$ to $(t+l_I,x-u_I)$
in $H_\OO$. Thus, with $k=k_\OO$,
\begin{equation}\label{lattice}
       k_I(t)=(NI)^{-1/2}\xi(I) k(t+l_I),\qquad
       Z(z)=\int_\R k(t)e^{zt}\,dt .
\end{equation}
To see the transform identity, unfold unit powers over the entire
$x$-line for $\re s>1$. The two signs give a factor two. The Jacobian
of $(t,x)\mapsto(\log(e^{t-2x}/d_K),\log(e^{t+2x}/d_K))$
has absolute determinant four. It cancels both factors of two, leaving
the two gamma integrals and the ideal sum in \eqref{completion}.

The dual lattice is $(2\sqrt2)^{-1}\OO$. Poisson summation gives
$1+H_\OO(t,x)=e^{-t}(1+H_\OO(-t,-x))$. Conjugation reverses $x$
and the constant has zero Fourier coefficient at our frequency.
Consequently $k$ is real and even and decays like $O(\exp(-c e^{|t|}))$
at both ends for some $c>0$. This proves that $Z$ is entire, real on
the real axis and even.

\begin{prop}\label{real}
For every real $t$ one has $k(t)>0$. In particular $Z$ has no real zero.
\end{prop}
\begin{proof}
Write $x_0=\pi/\sqrt2$, $x=x_0e^t$ and $B(r)=K_{i\tau}(r)$,
the modified Bessel function. Unfolding the $x$-coordinate of the
theta integral and using the integral for $K$ gives, for $t\ge0$,
\[
 k(t)=4 e^{t/2}\sum_{n\ge1}a_n B(nx),\qquad
 a_n=\sum_{NI=n}\xi(I).
\]
Here $a_n$ is real, $|a_n|\le n$ by counting ideals, and
$a_1=a_2=a_4=1$, $a_3=a_5=a_6=0$. The prime above $2$ has generator
$\sqrt2$, and $3,5$ are inert.

The Bessel equation and the decaying asymptotic
\cite[\S\S10.25, 10.32, 10.40]{DLMF} give
$y''(v)=(e^{2v}-\tau^2)y(v)$ for $y(v)=B(e^v)$, with $y>0$
and $y'<0$ for large $v$. Convexity continues both inequalities
back to $e^v=\tau$. For $0\le u\le\log(\tau/x_0)$ put
$g(u)=B(\tau e^{-u})$ and $\omega=(\tau^2-x_0^2)^{1/2}$.
Up to a possible first zero,
$g''+\omega^2g\ge0$ and $g'(0)>0$. The sine integral solution gives
$g(u)\ge g(0)\cos(\omega u)>g(0)/5$, since
$x_0>2.221$, $\tau<3.565$ and hence
$\omega\log(\tau/x_0)<1.34$. This excludes the first zero.

For $r\ge6$ the equation gives
$B''(r)=(1-\tau^2/r^2)B(r)-B'(r)/r\ge0.8^2B(r)$.
The function $e^{-0.8r}(B'(r)+0.8B(r))$ increases to zero, so
$B'(r)\le-0.8B(r)$. For $n\ge7$ we therefore have
\[
 \frac{B(nx)}{B(x)}\le5e^{-0.8(nx-\max(6,x))}
        \le 5e^{-0.8(nx_0-6)} .
\]
The sum of the last bound times $n$ is
$5e^{4.8}q^7(7-6q)/(1-q)^2<0.022$, where $q=e^{-0.8x_0}$.
For example, $q<0.17$ and $e^{4.8}<122$. The sum
$\sum_{n\ge7}nq^n$ increases with $q$, and substituting these
upper bounds gives less than $0.0218$. Thus the first term
dominates the whole possibly negative tail.
Evenness and \eqref{lattice} finish the proof.
\end{proof}

We use the classical boundary nonvanishing theorem for Hecke
$L$-functions and the usual local zero count and partial fraction
estimates \cite[Ch.~VII]{Neu}, \cite[Ch.~5]{IK}. In particular
$|\re\lambda|<1/2$ and
\begin{equation}\label{count}
 \sum_{y\le\im\lambda<y+1}m_\lambda\ll\log(3+|y|).
\end{equation}
The zeros are invariant under conjugation and reflection in the
imaginary axis. Proposition~\ref{real} now gives $\alpha_1=\alpha_2=b_*$,
including when the supremum is only approached.

\section{From the explicit formula to a compact operator}\label{explicit}
Let $J=[1,3/2)$ and $w=1_J-3\,1_{2J}+2\,1_{4J}$.
Its integrals against $du/u$ and $du/u^2$ vanish. The Mellin transform
$\int w(u)u^{-s}du/u$ is exactly $W(s)$ in \eqref{weights}.
For $P=A,D$ let $C_P$ have bilateral Laplace transform $P$,
with convention $\int C_P(x)e^{zx}dx$. Thus $C_A$ is the
autocorrelation of $e^{-x/2}w(e^x)$ and has compact support.
Both multipliers are even, real on the real axis, nonzero for
$|\re z|<1/2$ and strictly positive on the imaginary axis. On any
fixed vertical strip $A(z)\ll(1+|\im z|)^{-2}$. Since
$\re\cos(x+iy)=\cos x\cosh y$, for $0<a<\pi/2$ we have
\begin{equation}\label{decay}
 |D(x+iy)|\ll_a e^{-(\cos a)\cosh y}\quad (|x|\le a),\qquad
 |C_D(t)|\ll_a e^{-a|t|}.
\end{equation}
The second bound follows by moving the inversion line. We abbreviate
$C=C_D$. Estimate \eqref{count} gives absolute and locally uniform
convergence of the two series $U_P$.

Define $b_n=\sum_{N\mathfrak a=n}\Lambda_K(\mathfrak a)\xi(\mathfrak a)$,
where $\Lambda_K(\pp^k)=\log N\pp$ for $k\ge1$ and is zero otherwise.
In particular $b_n$ is real, $|b_n|\le2\log n$, and
$-\LL'(s)/\LL(s)=\sum_{n\ge2} b_n n^{-s}$ for $\re s>1$.
\begin{prop}\label{formula}
For either multiplier,
\begin{align}
 U_P(t)&=E_P(t)-\sum_{n\ge2}\frac{b_n}{\sqrt n}
   \{C_P(\log n-t)+C_P(-\log n-t)\},\label{ef}\\
 E_P(t)&=\log8\, C_P(t)+
 \int_\R e^{iyt}P(iy)\,2\re\frac{\gamma'}{\gamma}(\tfrac12+iy)
                  \frac{dy}{2\pi} .\notag
\end{align}
In particular $E_P$ is bounded independently of $t$.
\end{prop}
\begin{proof}
Integrate $P(z)e^{tz}Z'(z)/Z(z)$ on the lines $\re z=\pm1$,
subtracting the left integral from the right and dividing by $2\pi i$.
Horizontal sides can be taken at ordinates of distance
$\gg1/\log(3+|y|)$ from all zeros by \eqref{count}. Local partial
fractions then cost $O(\log^2(3+|y|))$, so the horizontal integrals
vanish. The residues give $U_P(t)$. By evenness both integrals become
one right-line integral with exponentials $e^{tz}+e^{-tz}$.
Use the Euler series there. Move only the conductor and gamma
integrals to $\re z=0$, crossing no poles. The two conductor constants
sum to $\log8$ and conjugation combines the gamma terms as displayed.
Stirling's bound and the decay of $P$ imply the last assertion.
\end{proof}

The kernel in Theorem~\ref{ordered} defines a trace-class operator.
Indeed each summand has rank one and trace norm at most
$T e^{T/2}|m_\lambda P(\lambda)|$. Its Hermitian form, taken linear
in the first entry, is
\begin{equation}\label{form}
 Q_T(f,g)=\sum_\lambda c_\lambda B_f(\lambda)
              \overline{B_g(-\bar\lambda)},\qquad
 B_f(z)=\int_0^T f(t)e^{zt}dt,\quad c_\lambda=m_\lambda P(\lambda).
\end{equation}
Here the integral pairs $f(t)\overline{g(s)}$ with $U_P(t-s)$.
A critical-line zero gives a positive square. The two terms for
$\lambda$ and $-\bar\lambda$ off the line form one Hermitian cross term.

\section{Growth of the ordered negative eigenvalues}\label{index}
We prove Theorem~\ref{ordered} using only the symmetries,
\eqref{count}, absolute summability of the coefficients, and
$c_\lambda\ne0$, $c_{-\bar\lambda}=\overline{c_\lambda}$,
$c_{iy}>0$ on the support. This explains why the same answer holds
before and after the extra smoothing.

\paragraph{A finite example.}
Imagine a symmetric zero set whose right half consists of
$0.20\pm3i$ and $0.07\pm5i$. The predicted rates, in order, are
$0.20,0.20,0.07,0.07,0,\ldots$. Increasing the multiplicity of the
first pair changes its coefficients but leaves this list unchanged.
The upper bound removes a fast mode by one linear condition.
The lower bound has to exhibit all four directions at their own scales.

\paragraph{Upper bound.}
Fix $d>\alpha_j$. There are fewer than $j$ points with $\re\lambda>d$.
Impose $B_f(\lambda)=0$ at each. This removes both terms of every
corresponding reflected pair. For $b=\re\lambda>0$ the product of
the two evaluation norms is
\[
 \left(\int_0^T e^{2bt}dt\int_0^T e^{-2bt}dt\right)^{1/2}
       =\frac{\sinh(bT)}{b}\le T e^{bT}.
\]
All remaining cross terms together cost $O(T e^{dT})\|f\|_2^2$.
The positive squares can be dropped for a lower bound on the form.
Min--max on this subspace gives the required upper rate as $d\downarrow \alpha_j$.

\paragraph{Lower bound.}
Assume $0<b<\alpha_j$ and choose $j$ fixed distinct points $\lambda_i$
with $\re\lambda_i>b$. The idea is to use two short packets near opposite
ends of the interval. The self-interactions have subexponential size,
while their mutual interaction travels almost the full length $T$.

Let $E$ consist of the points with $\re\lambda>b$ and
$|\im\lambda|\le4\sqrt T$. For large $T$ it contains all the chosen
points and $n=\#E=O(\sqrt T\log T)$. At the nodes $x_\mu=e^{-\mu/T}$
take the cardinal polynomials
\[
 P_i(x)=\prod_{\mu\in E\setminus\{\lambda_i\}}
       \frac{x-x_\mu}{x_{\lambda_i}-x_\mu}=\sum_k a_{ik}x^k .
\]
Each fixed $\lambda_i$ is separated from all other points by a positive
distance. As $|\mu-\lambda_i|/T=o(1)$ on this set,
$|x_{\lambda_i}-x_\mu|\gg_i T^{-1}$. Hence
$\sum_k|a_{ik}|\le(C_iT)^n=e^{o(T)}$. No spacing between the other
nodes is needed.

Let $\phi$ be the standard Gaussian density cut to $[-4\sqrt T,4\sqrt T]$,
and let $G$ be its bilateral transform. Uniformly for $|\re z|\le1/2$,
$G(z)=e^{z^2/2}+O(e^{-6T})$ by integrating the omitted tails.
With $R=5\sqrt T$, define
\begin{align*}
 p_i(t)&=\sum_k\overline{a_{ik}}\,\phi(t-R-k/T),\\
 q_i(t)&=\sum_k a_{ik}\,\phi(t-T+R+k/T).
\end{align*}
These functions have disjoint left and right supports inside $[0,T]$
for large $T$, and their norms are at most $e^{o(T)}$.
The product in \eqref{form} for $Q_T(q_i,p_l)$ is
\[
 e^{(T-2R)\lambda}G(\lambda)^2
       P_i(e^{-\lambda/T})P_l(e^{-\lambda/T}).
\]
The lack of a conjugation on the last polynomial is intentional.
On $E$ this vanishes unless $i=l$ and $\lambda=\lambda_i$.
Points with $\re\lambda\le b$ contribute $O(e^{bT+o(T)})$ in total.
Above the cutoff $G(\lambda)=O(e^{-6T})$, which absorbs even
$e^{T/2}$ and both polynomial norms. We obtain
\begin{equation}\label{diag}
 Q_T(q_i,p_l)=\delta_{il} c_{\lambda_i}e^{(T-2R)\lambda_i}
 G(\lambda_i)^2+O(e^{bT+o(T)}).
\end{equation}
Both self blocks have entries $e^{o(T)}$ in absolute value, since their
kernels only see distances $O(\sqrt T)$. Each main diagonal term in
\eqref{diag} has magnitude $e^{(\re\lambda_i)T+o(T)}$. Choose a unit
scalar $\omega_i$ making this term negative real after multiplication.
On combinations $\sum_i v_i(p_i+\omega_i q_i)$ the form is at most
$-e^{b'T}\sum_i|v_i|^2$ for large $T$, where
$b<b'<\min_i\re\lambda_i$. This also proves linear independence.
The squared norm is at most $e^{o(T)}\sum_i|v_i|^2$. Min--max gives
the lower rate $b$, and then $b\uparrow \alpha_j$. If $\alpha_j=0$ the lower
bound is immediate. This completes the proof of Theorem~\ref{ordered}.
\hfill$\square$

\section{Finding a large adjacent determinant}\label{sampling}
We turn to Theorem~\ref{three}. Two elementary observations handle
the sign and the oscillation separately.

\begin{lemma}[Propagation on one side]\label{propagate}
Let $m\ge1$ and let $y_i$ be real for $|i|\le2m$, with
$|y_0|=A_0>0$. Suppose $0\le\eta\le\sin^2(\pi/(6m))$ and
\[
       y_i^2-y_{i-1}y_{i+1}\le\eta A_0^2\qquad(|i|<2m).
\]
Put $\alpha=\arcsin\sqrt\eta$. In some direction $\delta=\pm1$
all the terms $y_{2k\delta}$, $0\le k\le m$, have the sign of $y_0$
and magnitude at least $A_0\cos(2k\alpha)\ge A_0/2$.
The upper limit on $\eta$ for the half-size conclusion is sharp.
\end{lemma}
\begin{proof}
Choose the larger neighbour in absolute value. Divide by $y_0$
and change the signs on all odd indices if necessary. Neither change
alters the normalized inequalities. On this side the resulting
sequence $z_j$ has $z_0=1$ and $z_1\ge\sqrt{1-\eta}$ by the central
inequality. Compare it with $c_j=\cos(j\alpha)$, which is positive
through $2m$ and satisfies $c_j^2-c_{j-1}c_{j+1}=\eta$.
Inductively, if $z_j\ge c_j$ and $z_j/z_{j-1}\ge c_j/c_{j-1}$, then
\[
 \frac{z_{j+1}}{z_j}\ge
 \frac{z_j}{z_{j-1}}\left(1-\frac{\eta}{z_j^2}\right)
 \ge\frac{c_j}{c_{j-1}}\left(1-\frac{\eta}{c_j^2}\right)
 =\frac{c_{j+1}}{c_j}.
\]
This proves both assertions of the induction. Conversely, take
$y_i=\cos(i\alpha)$ with $\alpha$ just above $\pi/(6m)$.
Both sides fall below half at the last index.
\end{proof}

\begin{lemma}[A positive average]\label{positive}
For $r>0$ and $0<\varphi\le2$ there is a polynomial with nonnegative
coefficients summing to one that vanishes at $r e^{\pm i\varphi}$
and has degree at most $\lfloor\pi/\varphi\rfloor+1$.
\end{lemma}
\begin{proof}
Put $k=\lfloor\pi/\varphi\rfloor$, $a=\pi-k\varphi$ and
$c=\varphi-a$. Divide
\[
 1+\frac{\sin c}{\sin\varphi}(x/r)^k+
      \frac{\sin a}{\sin\varphi}(x/r)^{k+1}
\]
by its value at one. At $x=r e^{i\varphi}$ the two nonconstant terms
before division sum to $-(\sin c\,e^{-ia}+\sin a\,e^{ic})/\sin\varphi=-1$.
This includes $a=0$.
\end{proof}
Such multiples of real quadratics are classical \cite{KK}. The useful
feature here is the control of their total degree together with the
normalization at one.

\subsection{Proof of Theorem \ref{three}}
The upper bound follows directly from $|U(t)|\ll e^{b_*|t|}$ and
$(N+1)h=o(T)$. It proves the theorem if $b_*=0$. Otherwise fix a point
$\lambda_0$ with $b=\re\lambda_0>0$ and choose $0<d_0<b$.
Set $E_H=\{\lambda:\re\lambda>d_0,\ |\im\lambda|\le H\}$.
Uniformly for $|j|\le N+1$,
\begin{equation}\label{short}
 u_j=\sum_{\lambda\in E_H}c_\lambda e^{T\lambda}e^{j\lambda/H}
       +O(e^{d_0T+o(T)}),\qquad c_\lambda=m_\lambda D(\lambda).
\end{equation}
Indeed the omitted high tail is $O(e^{-2T})$ by
\eqref{decay} with $a=1/2$, since $\cosh H\ge8(T+2)$.
All other omitted points are bounded by absolute summation.

First locate one large sample. Interpolate at $e^{\lambda/H}$ for
$\lambda\in E_H$ with the polynomial taking value one at the chosen
point and zero at the others. The imaginary parts after scaling lie
in $[-1,1]$, so the distance to the chosen node is $\gg_{\lambda_0}1/H$
for all other nodes. In fact $(e^z-1)/z$ stays bounded away from zero
on the resulting rectangle of differences. The sum of the absolute
coefficients is at most $(C_{\lambda_0} H)^{\#E_H}=e^{o(T)}$ by
\eqref{count}. Applying the coefficients to \eqref{short} therefore
gives an index $0\le j_0<\#E_H$ for which
\begin{equation}\label{large}
                 A_0=|u_{j_0}|\ge e^{bT-o(T)}.
\end{equation}

Next, for each direction $\delta=\pm1$ and each conjugate pair in
$E_H$ use Lemma~\ref{positive} with
$r=e^{2\delta\re\lambda/H}$ and $\varphi=2|\im\lambda|/H$.
Proposition~\ref{real} ensures $\varphi>0$.
Multiplying the polynomials gives coefficients $p_k^\delta\ge0$
of sum one and degree at most
\[
 m=\sum_{\substack{\lambda\in E_H\\\im\lambda>0}}
     \left(\left\lfloor\frac{\pi H}{2\im\lambda}\right\rfloor+1\right).
\]
By \eqref{count}, $\#E_H\ll H\log(2H)$ and the sum of the reciprocal
positive ordinates up to $H$ is $O(\log^2(2H))$.
There are only finitely many ordinates below one, none zero.
Hence $j_0+2m+1<N$ eventually. Each product kills every displayed
exponential in \eqref{short} on the corresponding even progression.
Padding coefficients by zeros, we get
\[
 \left|\sum_{k=0}^{m}p_k^\delta u_{j_0+2k\delta}\right|
             \le e^{d_0T+o(T)}\qquad(\delta=\pm1).
\]
Here $m\ge1$ since $E_H$ contains the chosen pair. Take
$\eta=\sin^2(\pi/(6m))$. If $M_N(T)\le\eta A_0^2$, Lemma~\ref{propagate} makes one of these
two averages at least $A_0/2$ in absolute value. This contradicts
\eqref{large}. Since $\log(1/\eta)=o(T)$, the lower rate is at least
$2b$. Taking the supremum proves the limit, without choosing a
rightmost zero. The asserted equivalence follows by taking logarithms.

For the shorter grid, the upper bound is unchanged. For the converse,
suppose $b_*>d\ge0.33$
and choose $b>d$, $d_0=0.33$. The density bound at $0.83$ in
\eqref{density} has exponent strictly less than one. Partial summation
now gives a bounded sum of reciprocal positive ordinates in $E_H$.
Thus $m=O(H)$ and $j_0=o(H)$, so $\lceil H\log H\rceil$ suffices.
This proves the short version as well. \hfill$\square$

\begin{cor}[Four translates]\label{four}
If $b_*>0$, on every sufficiently late block of \eqref{grid} there
is a $t=T+jh$ such that the matrix $(U(x-y))_{x,y\in\{0,h,t,t+h\}}$
has two negative eigenvalues of magnitude $e^{b_*T+o(T)}$.
\end{cor}
\begin{proof}
Choose $j$ maximizing the positive part. The off-diagonal block is
$\left(\begin{smallmatrix}u_j&u_{j+1}\\u_{j-1}&u_j\end{smallmatrix}\right)$.
The product of its singular values is $|\Delta_j|=e^{2b_*T+o(T)}$.
Each is at most $e^{b_*T+o(T)}$, so both have that rate. With the
two diagonal blocks set to zero the eigenvalues are the two signed
pairs of singular values. Restoring the bounded diagonal blocks
changes each ordered eigenvalue by $O(1)$.
\end{proof}

\section{Which prime pairs remain?}\label{ranges}
Put $X=e^T$, $v=jh$ and $C_v(n)=C(\log(n/X)-v)$. The weight for
the two norms is
\begin{equation}\label{pairweight}
 R_v(m,n)=C_v(m)C_v(n)
 -\frac{C_{v-h}(m)C_{v+h}(n)+C_{v+h}(m)C_{v-h}(n)}2 .
\end{equation}
The symmetrization is harmless in an ordered double sum. Define
\[
 \mathcal M_j=
 \sum_{\substack{p,q\ {\rm split\ primes}\\
         X^{-9/100}<|\log(p/q)|<T/25}}
 \frac{4\log p\log q}{\sqrt{pq}}\cos\theta_p\cos\theta_q\,R_v(p,q).
\]
Both primes are rational and both orders of a pair occur.

\paragraph{Inputs for the range estimates.}
Let $N_\xi(\sigma,Y)$ count zeros of $\LL$ with $\re\rho\ge\sigma$
and $|\im\rho|\le Y$, including multiplicities. We use
\begin{equation}\label{density}
 N_\xi(\sigma,Y)\ll_\eps Y^{r_\sigma+\eps},\qquad
 \begin{array}{c|ccc}
 \sigma&19/23&83/100&21/25\\ \hline
 r_\sigma&2/3&136/213&16/27
 \end{array}\quad(Y\ge2).
\end{equation}
These are the specializations at one power of \cite[Theorem A]{GaoL}.
Only the first and last columns are needed for the estimates of pairs.
We also use the specific half-plane bound
\begin{equation}\label{liu}
       \beta_\xi\le B=0.8475127441296088
\end{equation}
from \cite[Theorem 1.1]{Liu}, subject to the inputs listed in its
\S1.2. We state the dependence explicitly so that the reduction can
be used with other estimates.

\begin{main}[Removal of two ranges]\label{pairs}
Assume \eqref{density} and \eqref{liu}. Uniformly on either grid
of Theorem~\ref{three},
\[
          \Delta_j=\mathcal M_j+O_\eps(X^{0.659+\eps}).
\]
In particular, for $d\ge0.33$,
\[
 \beta_\xi\le\tfrac12+d\quad\Longleftrightarrow\quad
 \max_{|j|\le N}(\mathcal M_j)_+\le X^{2d+o(1)}
 \quad\text{along some sequence }X\longrightarrow\infty .
\]
\end{main}

\subsection{Start with the full Euler series}
Formula \eqref{ef} and boundedness of $E_D$ give
\begin{equation}\label{allpairs}
 \Delta_j=\sum_{m,n\ge2}\frac{b_m b_n}{\sqrt{mn}}R_v(m,n)
                   +O(X^{1/2+o(1)}).
\end{equation}
Indeed the reflected sum is $O(e^{-T+|v|+h})$ by \eqref{decay}
and the forward sum of absolute values is $O(X^{1/2+o(1)})$.
All factors $e^{O(|v|+h)}$ are $X^{o(1)}$ even on the longer grid.
In any subset of the double sum the cost of removing entries other
than first powers of split primes is $O(X^{1/2+o(1)})$. To see this,
in a unit logarithmic interval $[Y,eY]$ the total of $\log p$ over
$p^k$ with $k\ge2$ is $O(\sqrt Y)$ by Chebyshev's estimate for
squares and the elementary bound for higher powers. Division by the
square root of the norm and summation against \eqref{decay} cost
$O(1)$ per one-variable sum. This includes inert primes. The single
ramified prime at $2$ also costs $O(1)$. We keep all terms until
after estimating the two ranges.

\subsection{A mean square with two opposite tilts}
For $a=0,1,-1$ and $|v|\le(N+1)/H$ put
\[
 F_{v,a}(y)=\sum_{n\ge2}\frac{b_n}{\sqrt n}C_v(n)(n/X)^a n^{-iy}.
\]
The two nonzero choices let us extract a small factor from
large separations. Absolute convergence follows by taking a decay rate
strictly greater than $3/2$ in \eqref{decay}.

\begin{lemma}\label{meansq}
Under the assumptions of Theorem~\ref{pairs}, for $Y\ge1$,
\begin{equation}\label{ms}
 \int_{-Y}^Y |F_{v,a}(y)|^2\,dy\ll_\eps
 (XY)^\eps\left(X^{15/23}Y+X^{0.68}Y^{2/3}
                         +X^{2B-1}Y^{16/27}\right).
\end{equation}
\end{lemma}
\begin{proof}
Use bilateral inversion on $\re z=0.55$ to write $F_{v,a}(y)$ as
\[
 \frac{1}{2\pi i}\int_{(0.55)}
 D(z+a)e^{(T+v)z+av}
 \left(-\frac{\LL'}{\LL}(\tfrac12+z+iy)\right)\,dz.
\]
The factor $e^{av}$ comes from shifting the inversion variable.
Move to $\re z=-0.55$. Throughout, $|\re(z+a)|\le1.55<\pi/2$,
so the horizontal sides vanish along suitable heights as in
Proposition~\ref{formula}. A nontrivial zero contributes
\[
      -m_\lambda D(\lambda-iy+a)e^{(T+v)(\lambda-iy)+av}.
\]
The two trivial zeros at $s=\pm i\tau$ cost $O(X^{-1/2+o(1)})$.
On the new line the functional equation reads
\begin{equation}\label{reflection}
 -\frac{\LL'}{\LL}(s)=\log8+\frac{\gamma'}{\gamma}(s)
       +\frac{\gamma'}{\gamma}(1-s)+\frac{\LL'}{\LL}(1-s),
 \qquad s=\tfrac12+z+iy .
\end{equation}
The reflected series converges absolutely, and Stirling's estimate
bounds this integral by $O(X^{-0.55+o(1)}\log(3+|y|))$.

Split the zeros into the following groups. The middle column bounds
the squared exponential, up to $X^{o(1)}$, and the last column gives
the counting exponent in height.
\[
 \begin{array}{lcc}
 \toprule
 \re\rho &\text{size squared}&\text{counting exponent}\\
 \midrule
 <19/23& X^{15/23}&1\\
 {[19/23,21/25)}&X^{0.68}&2/3\\
 {[21/25,B]}&X^{2B-1}&16/27\\
 \bottomrule
 \end{array}
\]
For each group majorize $D$ by a constant times
$w_\lambda(y)=(1+|\im\lambda-y|)^{-6}$. Weighted Cauchy--Schwarz
costs one factor $\sum m_\lambda w_\lambda(y)\ll\log(3+|y|)$
by \eqref{count}. In the other factor, each weight has integral
$O(1)$ for $|\im\lambda|\le2Y$ and $O(Y|\im\lambda|^{-6})$
above $2Y$. In a row with count exponent $\kappa$ the integral
of the second weight sum is therefore bounded by a constant times
\[
 Y^{\kappa+\eps'}+
 \sum_{j\ge1}Y(2^jY)^{-6}(2^{j+1}Y)^{\kappa+\eps'}
 \ll Y^{\kappa+\eps'} .
\]
Use \eqref{count} for the first row and \eqref{density} for the
others. Multiplication by the middle column and summation over
the three rows give \eqref{ms}, taking $\eps'<\eps/2$ to absorb
logarithms and the subpower loss from translates.
\end{proof}

\subsection{Close norms}
Set $r=\log(m/n)$, $\delta=X^{-9/100}$ and $\eta=X^{-2}$.
Fix an even nonnegative smooth function of integral one supported
in $[-1,1]$ and denote its mass-preserving rescaling to $[-\eta,\eta]$
by $\psi_\eta$. Replace $1_{[-\delta,\delta]}$ by its convolution with
$\psi_\eta$. We account for the boundary at the end of the proof.
The Fourier transform in $r$, with exponential $e^{-iyr}$, is
\[
        O_A(\min(\delta,|y|^{-1})(1+\eta|y|)^{-A}).
\]
For each of the three products in \eqref{pairweight}, Fourier inversion
now gives the integral of a product of two $F$'s with $a=0$ and
opposite frequencies. Use Cauchy--Schwarz and \eqref{ms} before
taking absolute values of any prime coefficients. For $0<\kappa\le1$,
the dyadic sum of
$\min(\delta,Y^{-1})(1+\eta Y)^{-A}Y^\kappa$ for $Y\ge1$ is
$O(\delta^{1-\kappa}\log(2/\eta))$, by splitting at $1/\delta$
and $1/\eta$. The low frequencies $|y|\le1$ cost $O(\delta)$
times the bound at $Y=1$. The factor $Y^\eps$ in \eqref{ms}
costs at most $O(\eta^{-\eps})$ after reducing the decay exponent.
Rescaling $\eps$ gives the total
\begin{equation}\label{close}
 \ll_\eps X^\eps\left(
 X^{15/23}+X^{0.68-0.09/3}
                  +X^{2B-1-0.09(11/27)}\right).
\end{equation}
The largest of these exponents is $0.65835882159\ldots$.

\subsection{Distant norms}
Let $R=T/25$. For $r\ge R$ the identity
$1_{r\ge R}=e^{r-R}g_R(r)$ with
$g_R(r)=e^{-(r-R)}1_{r\ge R}$ transfers the size of the separation
to the two opposite tilts. More precisely,
\[
 e^{-(r-R)}(1_{[R,\infty)}*\psi_\eta)(r)
                 =\bigl(g_R*(e^{-\cdot}\psi_\eta)\bigr)(r).
\]
The right side has Fourier transform bounded by
$O_A((1+|y|)^{-1}(1+\eta|y|)^{-A})$, by integration by parts
in the rescaled smooth factor. Restoring the multiplier
$e^{r-R}=e^{-R}(m/X)(n/X)^{-1}$ gives the two series with $a=1,-1$.
By \eqref{ms} the dyadic sum costs at most
\begin{equation}\label{far}
       O_\eps(X^{2B-1-1/25+\eps})
             =O_\eps(X^{0.6550254882592176+\eps}).
\end{equation}
Indeed the factor $Y^{-1}$ controls every counting exponent in
\eqref{ms}, with a logarithm for exponent one. Exchanging $m,n$
treats $r\le-R$.

\subsection{Restoring sharp endpoints}
At each boundary $r_0$ the discrepancy is supported where
$|\log(m/n)-r_0|\le\eta$. For any of our translates put
$w_n=|b_n C_v(n)|/\sqrt n$ and use $w'_n$ for another translate.
By \eqref{decay},
\[
 \sum w_m\ll X^{1/2+o(1)},\qquad
 \sup_n w'_n\ll X^{-1/2+o(1)},\qquad
 \sup_n n w'_n\ll X^{1/2+o(1)}.
\]
For fixed $m$, eligible $n$ lie near $m e^{-r_0}$ in an interval
of relative length $O(\eta)$. The inner sum is therefore
$O(X^{-1/2+o(1)}+\eta X^{1/2+o(1)})$, uniformly in $r_0$.
This costs $X^{o(1)}$ in total, including equality at an endpoint.
Combining \eqref{allpairs}, \eqref{close} and \eqref{far} and removing
higher powers proves the first assertion of Theorem~\ref{pairs}.
Since $x\mapsto x_+$ is 1-Lipschitz and $0.659<2d$ for $d\ge0.33$,
Theorem~\ref{three} gives the equivalence. \hfill$\square$

\section{What the remaining estimate must do}
The diagonal and the widely separated pairs have different reasons
for being small. Close pairs gain a short Fourier weight. Distant
pairs pay for an exponential tilt. For the middle range the Fourier
weight at low frequencies has neither saving. Applying
Lemma~\ref{meansq} directly permits the exponent
$2B-1=0.6950254882592176$, about $0.02836$ above $2/3$.
An estimate just at the central scale would also be insufficient.
Theorem~\ref{three} needs a bound throughout each selected block.

A useful way of reading the exponents is to double the desired
distance from the critical line. For example, the target $5/6$
has distance $1/3$, whereas $0.83$ has distance $0.33$. The
resulting budgets are $2/3$ and $0.66$, respectively.

The remaining arithmetic problem can be stated without spectral
terminology. Bound the positive part of the sum with weight
\eqref{pairweight} and
\[
 4\cos\theta_p\cos\theta_q
      =2\cos(\theta_p-\theta_q)+2\cos(\theta_p+\theta_q)
\]
by $X^{2/3+o(1)}$ on one unbounded sequence of whole blocks.
A strict improvement in the exponent, within the error margin of
Theorem~\ref{pairs}, would improve the corresponding boundary.
At the critical line itself one must return to the full test in
Theorem~\ref{three}. The errors in Theorem~\ref{pairs} are too large
for that purpose.

\appendix
\section{Comparison with exponential smoothing}\label{original}
To relate the spectral normalization to the usual prime sum, put
$S(Y)=\sum_{n\ge2} b_n e^{-n/Y}$. For $Y\ge1$ one has exactly
\begin{align*}
 S(Y)={}&-\sum_\rho m_{\rho-1/2}\Gamma(\rho)Y^\rho
   -\frac{\LL'}{\LL}(0)-\sum_{\pm}\Gamma(\pm i\tau)Y^{\pm i\tau}\\
 &+\frac1{2\pi i}\int_{(-1/2)}\Gamma(s)Y^s
 \left(\log8+\frac{\gamma'}{\gamma}(s)
   +\frac{\gamma'}{\gamma}(1-s)+\frac{\LL'}{\LL}(1-s)\right)ds .
\end{align*}
The sum is over distinct nontrivial zeros. Mellin inversion starts
on $\re s=2$. Moving left crosses the nontrivial zeros, the pole of
$\Gamma(s)$ at zero and the two simple trivial zeros at $\pm i\tau$.
Simplicity follows from the gamma factors and boundary nonvanishing.
Equation \eqref{reflection} gives the displayed integral, which is
$O(Y^{-1/2})$ by Stirling's estimate. Thus for $\sigma\ge1/2$,
$\beta_\xi\le\sigma$ implies $S(Y)=O(Y^\sigma)$.
Conversely, bounds $S(Y)\ll_\eps Y^{\sigma+\eps}$ for every $\eps>0$
give holomorphic continuation of
\[
 \int_0^\infty S(Y)Y^{-s}\frac{dY}{Y}
            =-\Gamma(s)\frac{\LL'}{\LL}(s)
\]
to $\re s>\sigma$, since $S(Y)$ decays exponentially in $1/Y$
near zero. The gamma function has no zeros there. This gives the
same boundary, with a different quantifier on the scales.

\section{A local trace interpretation of the weight}\label{relative}
The formula \eqref{lattice} relates the angle to a lattice inclusion.
Here is a trace interpretation that keeps track of its multiplicity.
It uses a quotient defined directly by vanishing conditions. It does
not require an identification with a geometric Frobenius flow.
For related spectral and local constructions see \cite{Meyer,IV,V}.

For $\eta=0$ or $1/2$ and $l_\pp=\log N\pp$, put
\[
 Z_{I,\eta}(z)=Z(z)\prod_{\pp\mid I}
 (1-\xi(\pp)e^{-(z+\eta)l_\pp})^{v_\pp(I)} .
\]
For example, \eqref{lattice} gives the single factor modification
by subtracting $(N\pp)^{1/2-\eta}k_\pp$ from $k$.
Let $\mathcal H$ be the Hardy space of the strip $|\re z|<1$ with
the two boundary $L^2$ norms added in quadrature. For a divisor of
zeros $V$, let $\mathcal H[V]$ denote the closed subspace of functions
vanishing to the prescribed orders. Set
$\mathcal Q_I=\mathcal H/\mathcal H[\operatorname{div}_0 Z_{I,\eta}]$,
suppressing $\eta$. For $F(z)=P(z)e^{tz}$ or the bilateral transform
of a smooth compactly supported $f$, multiplication descends to
these quotients.

\begin{prop}\label{tr}
Multiplication by $F$ on $\mathcal Q_\OO$ has trace
$\sum_\lambda m_\lambda F(\lambda)$. On the kernel of the natural
map $\mathcal Q_I\to\mathcal Q_\OO$, its trace for the compactly
supported test is
\[
 \sum_{\pp\mid I}v_\pp(I)l_\pp
      \sum_{k\in\Z}\xi(\pp)^k e^{-\eta k l_\pp} f(k l_\pp).
\]
\end{prop}
\begin{proof}
List the zeros with repetitions as $\mu_j$. Identify the quotient
with the orthogonal complement of the vanishing subspace. Its
orthonormal basis is given by normalized evaluation kernels at $\mu_j$
multiplied by the strip Blaschke factors at earlier points. Indeed
division by each factor is isometric on the subspace vanishing there,
by the disk Hardy space factorization under a conformal map.
Iterating gives the basis for finite prefixes. A vector orthogonal
to every prefix vanishes to all the required orders, proving
completeness in the quotient.

For clarity, the strip kernel is proportional to
$\sec(\pi(z+\bar\mu)/4)$, as follows by mapping the strip to the
disk by $\tan(\pi z/4)$ with the square root derivative factor.
For $|\re\mu|\le1/2$ its normalized boundary values are
$O(e^{-\pi|\im z-\im\mu|/4})$. Blaschke factors have boundary
modulus one. The image of basis vector $j$ under compressed
multiplication therefore has norm $O_F((1+|\im\mu_j|)^{-2})$
by the boundary decay of $F$. These norms are summable by
\eqref{count} and the finitely many arithmetic progressions of
added zeros. The operator is trace class by its column expansion.
The diagonal entry is $F(\mu_j)$ by cancellation of the preceding
inner factors and the reproducing property.

The quotient map has invariant kernel. Subtract the traces on the
two quotients. For $\xi(\pp)=e^{i\theta}$ the added points are
$-\eta+i(\theta+2\pi n)/l_\pp$ with $n\in\Z$.
Poisson summation of $F$ on each progression gives the stated sum,
with repetitions counted even at coincident points.
\end{proof}
Taking $f(0)=1$ and support in $(-\log2,\log2)$ gives $\log NI$,
the logarithm of the lattice index. At a positive return $k l_\pp$
the same formula reads the $k$th power of the angle. For $\eta=1/2$
this positive return carries the factor $(N\pp)^{-k/2}$ in
\eqref{ef}. Negative returns in the relative trace have the opposite
tilt. The reflected half of \eqref{ef} comes from the functional
equation. In particular, the relative trace alone supplies no
positivity estimate for pairs of distinct primes.

\paragraph{Preparation.}
AI assistance was used extensively in deriving and checking the
arguments and drafting the text. The numerical checks accompanying
this article are separate from the proofs.

\end{document}